\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{hyperref}
\hypersetup{colorlinks=false,hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\Hd}{\dim_{\mathrm H}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\title{Counterexamples to the inhomogeneous Littlewood conjecture:\\ higher dimensions, Hausdorff dimension\\ and algebraic independence}
\author{Nikolay Moshchevitin \and Nikita Shulga}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For every $d\ge2$ we construct explicit algebraically independent real numbers $\alpha_1,\ldots,\alpha_d$ such that the set of shifts $(\eta_1,\ldots,\eta_d)\in\R^d$ for which all $2d$ numbers $\alpha_1,\ldots,\alpha_d,\eta_1,\ldots,\eta_d$ are algebraically independent over $\Q$ and
\[
\inf_{q\in\Z}\Bigl|q-\frac12\Bigr|\prod_{i=1}^d\norm{\alpha_iq-\eta_i}>0
\]
has full Hausdorff dimension. The constants can be taken arbitrarily close to the optimal value $2^{-(d+1)}$. For $d=2$ we also give explicit algebraically independent numbers $\alpha_1,\alpha_2,\eta_1,\eta_2$ with $\inf_{q\in\Z\setminus\{0\}}|q|\cdot\norm{\alpha_1q-\eta_1}\cdot\norm{\alpha_2q-\eta_2}>0$. This strengthens the recent disproof of the inhomogeneous Littlewood conjecture in arXiv:2612.15829.
\end{abstract}

\section*{How this note came about}
We would like to tell the reader openly how the present note came about. Soon after the paper \cite{moshnew} of the first author, which disproves the inhomogeneous Littlewood conjecture, appeared on arXiv, the two of us gave its text to an AI system (ChatGPT 6 Pro) and asked it three questions. Does the construction of \cite{moshnew} admit
\begin{enumerate}[label=(\alph*),leftmargin=2.5em]
\item a multidimensional version;
\item a version in which the set of admissible shifts has full Hausdorff dimension;
\item a version in which the numbers involved are algebraically, and not only linearly, independent over $\Q$?
\end{enumerate}
All three answers turned out to be positive. They are collected in Theorems~\ref{thm:one}--\ref{thm:three} below, and the rest of the note presents the proofs. We hope that the reader will find such an open account of the origin of these results appropriate, and we thank the reader for their understanding.

\section{Introduction and the main results}
The famous Littlewood conjecture, formulated around 1930 and still open, asserts that
\[
\liminf_{q\to\infty}q\norm{\alpha_1q}\norm{\alpha_2q}=0
\]
(here $\norm{x}=\min_{a\in\Z}|x-a|$ is the distance to the nearest integer) for all real $\alpha_1,\alpha_2$. Its inhomogeneous analogue is the statement
\begin{equation}\label{eq:inhom}
\liminf_{|q|\to\infty}|q|\norm{\alpha_1q-\eta_1}\norm{\alpha_2q-\eta_2}=0
\quad\text{for all }\eta_1,\eta_2\in\R.
\end{equation}
It is known that \eqref{eq:inhom} cannot hold if $1,\alpha_1,\alpha_2$ are linearly dependent over $\Q$ (see \cite{shapira}; for positive $q$ see also \cite[Corollary~1]{mosh}, which follows from Khintchine's theorem \cite{khintchine}). The natural question is therefore whether \eqref{eq:inhom} holds whenever $1,\alpha_1,\alpha_2$ are linearly independent over $\Q$. This problem has been well known to specialists for a long time. To the best of our knowledge, however, it was first formulated explicitly in the literature relatively recently, in the papers of Bugeaud \cite[Question~5]{bugeaud1} and \cite[Problem~24]{bugeaud2}. More recently, Chow and Jones \cite[Conjecture~1.3]{chow} restated this question as a conjecture, which they call the inhomogeneous Littlewood conjecture.

In \cite{mosh} it was shown that for every sufficiently regular function $\psi(q)$ increasing to infinity there exist $\alpha_1,\alpha_2$, with $1,\alpha_1,\alpha_2$ linearly independent over $\Q$, such that the set of pairs $(\eta_1,\eta_2)\in\R^2$ satisfying
\[
\inf_{q\ge1}q\,\psi(q)\norm{\alpha_1q-\eta_1}\norm{\alpha_2q-\eta_2}>0
\]
is $\frac12$-winning in the sense of Schmidt games \cite{schmidt} (see \cite[Theorem~3]{mosh} and its proof). In the recent paper \cite{moshnew} the first author showed that the factor $\psi(q)$ is not necessary: he constructed explicit numbers $\alpha_1,\alpha_2$, with $1,\alpha_1,\alpha_2$ linearly independent over $\Q$, and $\eta_1,\eta_2$ such that $\inf_{q\in\Z\setminus\{0\}}|q|\cdot\norm{\alpha_1q-\eta_1}\cdot\norm{\alpha_2q-\eta_2}>0$, so that \eqref{eq:inhom} fails. The construction of \cite{moshnew} is related to the one in \cite{schleischitz}. In the present note we show that this construction admits a multidimensional version, that the corresponding sets of admissible shifts have full Hausdorff dimension, and that all the numbers involved can be chosen algebraically independent over $\Q$.

For an even integer $b\ge2$ put
\begin{equation}\label{eq:alpha}
\alpha_1=\sum_{k\ge0}b^{-(2k+1)!},\qquad
\alpha_2=\sum_{k\ge1}b^{-(2k)!},\qquad
\eta_1=\frac{1+\alpha_1}{2},\quad \eta_2=\frac{1+\alpha_2}{2}.
\end{equation}
Let
\begin{equation}\label{eq:denom}
D_{-1}=D_0=1,\qquad D_j=b^{j!},\qquad
\lambda_j=\frac{D_{j-1}D_{j-2}}{D_j}\quad(j\ge1),
\end{equation}
and define
\begin{equation}\label{eq:constants}
A_b=\frac{(b-1)(b^2-b+1)}{8b^3},\qquad
c_b=A_b\prod_{j\ge3}(1-\lambda_j),\qquad
c'_b=A_b\prod_{j\ge3}(1-3\lambda_j).
\end{equation}
Both products are positive.

\begin{theorem}\label{thm:one}
For the numbers \eqref{eq:alpha} the following assertions hold.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item The numbers $\alpha_1,\alpha_2$ are algebraically independent over $\Q$.
\item For every integer $q$,
\begin{equation}\label{eq:one}
\left|q-\frac12\right|\norm{\alpha_1q-\eta_1}\norm{\alpha_2q-\eta_2}\ge c_b>0.
\end{equation}
\end{enumerate}
\end{theorem}

In particular, $1,\alpha_1,\alpha_2$ are linearly independent over $\Q$. By \eqref{eq:one}, the product
\[
|q|\cdot\norm{\alpha_1q-\eta_1}\cdot\norm{\alpha_2q-\eta_2}
\]
is at least $c_b$ for $q\ge1$ and at least $\frac23c_b$ for $q\le-1$, and, as $|q|/|q-\frac12|\to1$, the lower limit in \eqref{eq:inhom} is at least $c_b$.

We can also choose the shifts to be independent of the slopes. Put
\begin{equation}\label{eq:shift}
\eta'_1=\frac{1+\alpha_1}{2}+\sum_{k\ge1}b^{-2k(2k)!},\qquad
\eta'_2=\frac{1+\alpha_2}{2}+\sum_{k\ge1}b^{-(2k+1)(2k+1)!}.
\end{equation}
\begin{theorem}\label{thm:two}
For the numbers \eqref{eq:alpha} and \eqref{eq:shift} the following assertions hold.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item The four numbers $\alpha_1,\alpha_2,\eta'_1,\eta'_2$ are algebraically independent over $\Q$.
\item For every integer $q$,
\begin{equation}\label{eq:two}
\left|q-\frac12\right|\norm{\alpha_1q-\eta'_1}\norm{\alpha_2q-\eta'_2}\ge c'_b>0.
\end{equation}
\end{enumerate}
\end{theorem}

The same construction gives a set of shifts of full Hausdorff dimension for one fixed $d$-tuple of slopes. We state this in arbitrary dimension. For integers $d\ge2$ and even $b\ge2$, put
\begin{equation}\label{eq:dim}
D_j=b^{j!}\ (j\ge1),\qquad D_j=1\ (j\le0),\qquad
\alpha_i=\sum_{k\ge0}\frac1{D_{i+kd}}\quad(1\le i\le d),
\end{equation}
\begin{equation}\label{eq:dimconstant}
\lambda_j=\frac{D_{j-1}D_{j-d}}{D_j},\qquad
c_{b,d}=\frac{(b-1)(b^2-b+1)}{2^{d+1}b^3}\prod_{j\ge3}(1-\lambda_j).
\end{equation}
For $d=2$ these are the numbers \eqref{eq:alpha}, and $c_{b,2}=c_b$.
\begin{theorem}\label{thm:three}
For the numbers $\alpha_1,\ldots,\alpha_d$ in \eqref{eq:dim}, the following assertions hold.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item The numbers $\alpha_1,\ldots,\alpha_d$ are algebraically independent over $\Q$.
\item For every $0<c<c_{b,d}$ there is a compact set $K\subset\R^d$ of Hausdorff dimension $d$ such that for all $(\eta_1,\ldots,\eta_d)\in K$ and all integers $q$,
\begin{equation}\label{eq:uniformdim}
\left|q-\frac12\right|\prod_{i=1}^d\norm{\alpha_iq-\eta_i}\ge c.
\end{equation}
The subset of $K$ for which $\alpha_1,\ldots,\alpha_d,\eta_1,\ldots,\eta_d$ are algebraically independent also has Hausdorff dimension $d$.
\item For every nonempty open set $U\subset\R^d$ and $0<c<c_{b,d}$, the set of shifts $(\eta_1,\ldots,\eta_d)\in U$ for which all $2d$ numbers are algebraically independent and
\begin{equation}\label{eq:liminfdim}
\liminf_{|q|\to\infty}|q|\prod_{i=1}^d\norm{\alpha_iq-\eta_i}\ge c
\end{equation}
has Hausdorff dimension $d$.
\end{enumerate}
\end{theorem}

Since $c_{b,d}\to2^{-(d+1)}$ as $b\to\infty$ through even integers, the bounds in Theorem~\ref{thm:three} can be made arbitrarily close to $2^{-(d+1)}$. In particular, for any $0<\varepsilon<1$ it is enough to take an even $b\ge2/\varepsilon$ to obtain $c_{b,d}>(1-\varepsilon)2^{-(d+1)}$. We show in Section~\ref{sec:concl} that $2^{-(d+1)}$ is the best possible upper bound under algebraic independence.

The inequalities \eqref{eq:one} and \eqref{eq:two} were obtained in \cite{moshnew} with slightly smaller constants; the improvement comes from the exact computation in Lemma~\ref{lem:init} below. The algebraic independence statements and Theorem~\ref{thm:three} are new.

\section{Proofs of Theorems~\ref{thm:one}(ii) and \ref{thm:two}(ii)}
For a real number $x$ and a positive integer $D$ write
\[
|x|_D=D\norm{\frac{x}{D}};
\]
this is the distance from $x$ to the nearest multiple of $D$. In particular, $|x|_D\le D/2$, and $|x|_D=|x|$ if $|x|\le D/2$. We begin with the elementary inequality used in the construction.
\begin{lemma}\label{lem:transport}
Let $E,T$ be positive integers, $D=ET$, $a$ an integer and $y$ a real number. Then
\begin{equation}\label{eq:transport}
|y|_D\norm{\frac aT+\frac yD}\ge
|y|_E\left(\norm{\frac aT}-\frac{|y|_E}{D}\right).
\end{equation}
\end{lemma}
\begin{proof}
Both sides are $D$-periodic in $y$ and do not change under $(a,y)\mapsto(-a,-y)$. Thus we may put $y=Du$ with $0\le u\le\frac12$. Then $|y|_D=Du$ and $|y|_E=E\norm{Tu}$, and after division by $D$ inequality \eqref{eq:transport} becomes
\[
u\theta\ge z\bigl(\norm{a/T}-z\bigr),\qquad\text{where}\quad z=T^{-1}\norm{Tu},\quad \theta=\norm{a/T+u}.
\]
We have $0\le z\le u$, as $\norm{Tu}\le Tu$. By the triangle inequality, $\norm{a/T}\le\theta+u$. If $n$ is the integer nearest to $a/T+u$, then $\theta=T^{-1}|a-nT+Tu|\ge T^{-1}\norm{Tu}=z$, because $a-nT\in\Z$. Consequently
\[
u\theta-z\bigl(\norm{a/T}-z\bigr)
\ge u\theta-z(\theta+u-z)=(u-z)(\theta-z)\ge0.\qedhere
\]
\end{proof}

Consider the rational approximations
\begin{equation}\label{eq:xi}
\xi_{-1}=\xi_0=0,\qquad \xi_j=\xi_{j-2}+\frac1{D_j}\quad(j\ge1).
\end{equation}
Then $\xi_j\to\alpha_1$ as $j\to\infty$ through odd values and $\xi_j\to\alpha_2$ as $j\to\infty$ through even values. For $y\in\frac12+\Z$ put
\begin{equation}\label{eq:P}
x_j=\norm{\xi_jy-\frac12}\quad(j\ge-1),\qquad
P_j=|y|_{D_j}x_jx_{j-1}\quad(j\ge0).
\end{equation}
Notice that, since $b$ is even,
\begin{equation}\label{eq:div}
2D_{j-2}\mid\frac{D_j}{D_{j-1}}\quad(j\ge1),\qquad
\lambda_1=\lambda_2=\frac1b,\quad
\lambda_j\le b^{-j}\quad(j\ge3).
\end{equation}

\begin{lemma}\label{lem:parity}
For every $j\ge-1$ the number $2D_j(\xi_jy-\frac12)$ is an odd integer. Hence
\begin{equation}\label{eq:parity}
x_j\ge\frac1{2D_j}.
\end{equation}
\end{lemma}
\begin{proof}
For $j=-1,0$ this number equals $-1$. For $j\ge1$,
\[
D_j\xi_j=1+\sum_{\substack{1\le l<j\\l\equiv j\ (\mathrm{mod}\,2)}}\frac{D_j}{D_l}
\]
is odd, because every term $D_j/D_l$ with $l\le j-2$ is divisible by $D_j/D_{j-1}$, which is even by \eqref{eq:div}. Since $2y$ is odd and $D_j$ is even, the integer $D_j\xi_j(2y)-D_j$ is odd. This implies \eqref{eq:parity}.
\end{proof}

\begin{lemma}\label{lem:rec}
For every $j\ge1$ one has
\begin{equation}\label{eq:rec}
P_j\ge(1-\lambda_j)P_{j-1}.
\end{equation}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:transport} with $E=D_{j-1}$, $D=D_j$, $T=D_j/D_{j-1}$ and
\[
a=T\left(\xi_{j-2}y-\frac12\right)\in\Z.
\]
Here integrality follows from \eqref{eq:div} and Lemma~\ref{lem:parity}. Since $\xi_j=\xi_{j-2}+1/D_j$, we have
\[
|y|_{D_j}x_j\ge|y|_{D_{j-1}}
\left(x_{j-2}-\frac{|y|_{D_{j-1}}}{D_j}\right).
\]
Now $|y|_{D_{j-1}}\le D_{j-1}/2$ and $x_{j-2}\ge1/(2D_{j-2})$, whence
\[
|y|_{D_j}x_j\ge(1-\lambda_j)|y|_{D_{j-1}}x_{j-2}.
\]
Multiplying by $x_{j-1}$ proves \eqref{eq:rec}.
\end{proof}

To improve the initial estimate, we compute $P_2$ exactly.
\begin{lemma}\label{lem:init}
For the approximations \eqref{eq:xi} one has
\begin{equation}\label{eq:min}
\min_{y\in\frac12+\Z}P_2=A_b=\frac{(b-1)(b^2-b+1)}{8b^3}.
\end{equation}
\end{lemma}
\begin{proof}
Here $D_1=b$ and $D_2=b^2$. The expression $P_2$ is $b^2$-periodic and even in $y$ (note that $\norm{-t-\frac12}=\norm{t-\frac12}$). Hence we may put $y=u/2$, where $u$ is odd and $1\le u\le b^2-1$. Then $|y|_{b^2}=\frac u2$, $x_2=\frac{b^2-u}{2b^2}$ and $x_1=\frac{r(u)}{2b}$, where
\[
r(u)=\operatorname{dist}\bigl(u,(2\Z+1)b\bigr).
\]
Thus
\[
P_2(u/2)=\frac{u(b^2-u)r(u)}{8b^3}.
\]
Since $b^2-(2\Z+1)b=(2\Z+1)b$, this expression does not change under $u\mapsto b^2-u$, and we may suppose that $u\le b^2/2$. As $u$ is odd and $(2\Z+1)b\subset2\Z$, we have $r(u)\ge1$. If $b-1\le u\le b^2/2$, then $u(b^2-u)\ge(b-1)(b^2-b+1)$. If $1\le u\le b-1$, then $r(u)=b-u$, and the function $f(u)=u(b^2-u)(b-u)$ is log-concave on $[1,b-1]$, so its minimum on this interval is attained at an endpoint; moreover $f(1)=(b-1)(b^2-1)\ge(b-1)(b^2-b+1)=f(b-1)$. Equality in \eqref{eq:min} holds at $u=b-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}(ii)]
By Lemmas~\ref{lem:rec} and \ref{lem:init}, for $j\ge2$,
\[
P_j\ge A_b\prod_{l=3}^{j}(1-\lambda_l)\ge c_b.
\]
For fixed $y\in\frac12+\Z$, we have $|y|_{D_j}=|y|$ for all sufficiently large $j$. As $j\to\infty$, the two factors $x_j,x_{j-1}$ approach $\norm{\alpha_1y-\frac12}$ and $\norm{\alpha_2y-\frac12}$ in some order. Therefore
\[
|y|\norm{\alpha_1y-\frac12}\norm{\alpha_2y-\frac12}\ge c_b.
\]
Putting $y=q-\frac12$, so that $\alpha_iy-\frac12=\alpha_iq-\eta_i$, gives \eqref{eq:one}.
\end{proof}

For Theorem~\ref{thm:two}, define partial shifts by
\begin{equation}\label{eq:beta}
\beta_{-1}=\beta_0=\beta_1=\beta_2=0,\qquad
\beta_j=\beta_{j-2}+\frac{D_{j-1}}{D_j}\quad(j\ge3).
\end{equation}
Since $D_{j-1}/D_j=b^{-(j-1)\cdot(j-1)!}$, the limits of $\beta_j$ through odd and through even values of $j$ are
\[
\gamma_1=\eta'_1-\frac{1+\alpha_1}{2}\qquad\text{and}\qquad \gamma_2=\eta'_2-\frac{1+\alpha_2}{2},
\]
respectively.

\begin{lemma}\label{lem:shift}
Put $x'_j=\norm{\xi_jy-\frac12-\beta_j}$ and $P'_j=|y|_{D_j}x'_jx'_{j-1}$. Then $P'_2=P_2$, and
\begin{equation}\label{eq:shiftrec}
P'_j\ge(1-3\lambda_j)P'_{j-1}\qquad(j\ge3).
\end{equation}
\end{lemma}
\begin{proof}
Since $D_j\beta_j\in\Z$, the integer $2D_j(\xi_jy-\frac12-\beta_j)$ is odd by Lemma~\ref{lem:parity}. Thus $x'_j\ge1/(2D_j)$ for all $j\ge-1$. As $\beta_1=\beta_2=0$, we have $P'_2=P_2$. For $j\ge3$ put $T=D_j/D_{j-1}$ and $a=T(\xi_{j-2}y-\frac12-\beta_{j-2})$; then $a\in\Z$ by \eqref{eq:div}. Since $\xi_j=\xi_{j-2}+1/D_j$ and $\beta_j=\beta_{j-2}+1/T$, the new phase equals
\[
\xi_jy-\frac12-\beta_j=\frac{a-1}{T}+\frac{y}{D_j}.
\]
Lemma~\ref{lem:transport} (with $a-1$ in place of $a$), followed by the triangle inequality $\norm{\frac{a-1}T}\ge x'_{j-2}-\frac1T$ and by $|y|_{D_{j-1}}\le D_{j-1}/2$, gives
\begin{align*}
|y|_{D_j}x'_j&\ge|y|_{D_{j-1}}\left(x'_{j-2}-\frac1T-\frac{|y|_{D_{j-1}}}{D_j}\right)
\ge |y|_{D_{j-1}}\left(x'_{j-2}-\frac{3D_{j-1}}{2D_j}\right)\\
&\ge(1-3\lambda_j)|y|_{D_{j-1}}x'_{j-2},
\end{align*}
where at the last step we used $x'_{j-2}\ge1/(2D_{j-2})$. Multiplying by $x'_{j-1}$ proves \eqref{eq:shiftrec}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}(ii)]
Note that $3\lambda_j\le3b^{-3}<1$ for $j\ge3$. Iterating \eqref{eq:shiftrec} from $P'_2=P_2\ge A_b$, we get $P'_j\ge c'_b$ for all $j\ge2$. Letting $j\to\infty$ exactly as above and putting $y=q-\frac12$, so that $\alpha_iy-\frac12-\gamma_i=\alpha_iq-\eta'_i$, we obtain \eqref{eq:two}.
\end{proof}

\section{Algebraic independence}
We prove the remaining assertions of Theorems~\ref{thm:one} and \ref{thm:two}, together with Theorem~\ref{thm:three}(i). The argument uses the fact that the rational approximations have denominators much smaller than the reciprocals of their errors.

\begin{lemma}\label{lem:alg}
Let $D_j$ be positive integers and let $\mathbf z_j\in D_j^{-1}\Z^d$ converge to $\mathbf z\in\R^d$. Suppose that, for each fixed $m\ge1$,
\begin{equation}\label{eq:alghyp}
D_j^m\norm{\mathbf z-\mathbf z_j}_\infty\longrightarrow0.
\end{equation}
Assume that at each step $\mathbf z_j-\mathbf z_{j-1}$ changes only one coordinate, by a nonzero amount tending to zero, and that each coordinate is changed infinitely often. Then the coordinates of $\mathbf z$ are algebraically independent over $\Q$.
\end{lemma}
\begin{proof}
Suppose that a nonzero polynomial $F\in\Z[X_1,\ldots,X_d]$ vanishes at $\mathbf z$, and choose one of least total degree $m$. On a bounded neighbourhood of $\mathbf z$ the polynomial is Lipschitz, so \eqref{eq:alghyp} implies
\[
D_j^mF(\mathbf z_j)\in\Z,\qquad |D_j^mF(\mathbf z_j)|\longrightarrow0.
\]
Thus $F(\mathbf z_j)=0$ for all large $j$. Choose a coordinate $i$ for which $\partial F/\partial X_i$ is not the zero polynomial. Along the steps changing the $i$th coordinate, divide $F(\mathbf z_j)-F(\mathbf z_{j-1})=0$ by that coordinate increment and let $j\to\infty$; by the mean value theorem we obtain $(\partial F/\partial X_i)(\mathbf z)=0$, contradicting the choice of $F$.
\end{proof}

For the slopes in \eqref{eq:dim}, let $\mathbf z_j$ be the vector obtained by truncating every series at index $j$. The coordinates of $\mathbf z_j$ have denominators dividing $D_j$, and
\[
\norm{\boldsymbol\alpha-\mathbf z_j}_\infty\le\frac2{D_{j+1}},\qquad
\frac{D_j^m}{D_{j+1}}=D_j^{m-j-1}\longrightarrow0
\]
for every fixed $m$. Only one coordinate changes at each step, so Lemma~\ref{lem:alg} proves algebraic independence of $\alpha_1,\ldots,\alpha_d$, including Theorem~\ref{thm:one}(i) and Theorem~\ref{thm:three}(i).

To treat the shifts \eqref{eq:shift}, let $\mathbf z_j\in\R^4$ be the simultaneous rational truncations of $\mathbf z=(\alpha_1,\alpha_2,\gamma_1,\gamma_2)$. All four coordinates have denominators dividing $D_j$, while
\[
\norm{\mathbf z-\mathbf z_j}_\infty\ll\frac{D_j}{D_{j+1}}=D_j^{-j}.
\]
If $F\in\Z[X_1,X_2,Y_1,Y_2]$ is a nonzero polynomial of minimum degree vanishing at $\mathbf z$, the same integer argument shows that $F(\mathbf z_j)=0$ for all sufficiently large $j$. For $j\ge3$ the only nonzero increments at step $j$ are
\[
\Delta X_i=\frac1{D_j},\qquad \Delta Y_i=\frac{D_{j-1}}{D_j},
\]
where $i=1$ if $j$ is odd and $i=2$ if $j$ is even. Dividing $F(\mathbf z_j)-F(\mathbf z_{j-1})=0$ by $D_{j-1}/D_j$ and passing to the limit along the updates of each coordinate gives
\[
\frac{\partial F}{\partial Y_1}(\mathbf z)=\frac{\partial F}{\partial Y_2}(\mathbf z)=0.
\]
By minimality of the degree of $F$, both partial derivatives vanish identically. Hence $F$ depends only on $X_1,X_2$, contradicting the algebraic independence of $\alpha_1,\alpha_2$. The four numbers $\alpha_1,\alpha_2,\gamma_1,\gamma_2$ are therefore algebraically independent. The rational affine change from $\gamma_i$ to $\eta'_i$ proves Theorem~\ref{thm:two}(i).

\section{More general denominators}
For the proof of Theorem~\ref{thm:three}, we need a form of Lemma~\ref{lem:rec} in which the successive terms may be assigned to different coordinates and the shifts may vary.

\begin{theorem}\label{thm:general}
Let $d\ge1$. At each stage $j\ge1$ choose a coordinate $i(j)\in\{1,\ldots,d\}$, and let $p(j)$ be the preceding stage at which that coordinate was chosen, with $p(j)=0$ if it has not been chosen before. Suppose $D_0=1$, the $D_j$ are positive integers with $D_{j-1}\mid D_j$, and
\begin{equation}\label{eq:generaldiv}
2D_{p(j)}\mid\frac{D_j}{D_{j-1}}\qquad(j\ge1).
\end{equation}
For signs $\sigma_j\in\{-1,1\}$ and integers $v_j$, put
\[
\lambda_j=\frac{D_{j-1}D_{p(j)}}{D_j},\qquad \rho_j=(1+2|v_j|)\lambda_j.
\]
Assume $\rho_j<1$ for every $j$ and $\sum_j\rho_j<\infty$. Then the series
\begin{equation}\label{eq:generalseries}
\alpha_i=\sum_{i(j)=i}\frac{\sigma_j}{D_j},\qquad
\eta_i=\frac{1+\alpha_i}{2}+\sum_{i(j)=i}v_j\frac{D_{j-1}}{D_j}
\end{equation}
converge absolutely and satisfy, for all integers $q$,
\begin{equation}\label{eq:generalthm}
\left|q-\frac12\right|\prod_{i=1}^d\norm{\alpha_iq-\eta_i}
\ge\frac1{2^{d+1}}\prod_{j\ge1}(1-\rho_j)>0.
\end{equation}
\end{theorem}
\begin{proof}
Let $\xi_{i,j}$ and $\beta_{i,j}$ denote the partial sums in \eqref{eq:generalseries} through stage $j$, omitting $(1+\alpha_i)/2$ from $\beta_{i,j}$. For $y\in\frac12+\Z$ put
\[
x_{i,j}=\norm{\xi_{i,j}y-\frac12-\beta_{i,j}},\qquad
P_j=|y|_{D_j}\prod_{i=1}^d x_{i,j}.
\]
If the last update of coordinate $i$ occurred at stage $h\ge1$, then $2D_h(\xi_{i,j}y-\frac12-\beta_{i,j})$ is an odd integer: $D_h\xi_{i,j}$ is odd, $D_h\beta_{i,j}$ is an integer, and $D_h$ is even. For a coordinate not yet updated, its phase equals $-\frac12$. Thus in either case
\[
x_{i,j}\ge\frac1{2D_h},
\]
where $h=0$ for an unupdated coordinate.

At stage $j$, abbreviate $i=i(j)$, $E=D_{j-1}$, $H=D_{p(j)}$, $D=D_j$ and $T=D/E$. The old phase $f=\xi_{i,j-1}y-\frac12-\beta_{i,j-1}$ satisfies $Tf\in\Z$ by \eqref{eq:generaldiv}. The new phase is
\[
f+\frac{\sigma_jy-v_jE}{D}=\frac{Tf-v_j}{T}+\frac{\sigma_jy}{D}.
\]
Lemma~\ref{lem:transport} (with $\sigma_jy$ in place of $y$) and the triangle inequality imply
\begin{align*}
|y|_D x_{i,j}&\ge |y|_E\left(\norm{f}-\frac{|v_j|}{T}-\frac{|y|_E}{D}\right)\\
&\ge |y|_E\left(\norm{f}-\frac{(1+2|v_j|)E}{2D}\right)\\
&\ge(1-\rho_j)|y|_E x_{i,j-1},
\end{align*}
where at the last step we used $\norm f=x_{i,j-1}\ge1/(2H)$. All other factors remain unchanged. Hence $P_j\ge(1-\rho_j)P_{j-1}$. Since $P_0=2^{-(d+1)}$, iteration proves the finite-product bound. Divisibility implies $D_j\ge2D_{j-1}$; moreover $D_j^{-1}\le\lambda_j$ and $|v_j|D_{j-1}/D_j\le\rho_j/2$. Thus the series converge absolutely. For fixed $y$, letting $j\to\infty$ and then putting $y=q-\frac12$ gives \eqref{eq:generalthm}.
\end{proof}

The same argument may begin at stage $N$. If $P_N(y)\ge A$ for all half-integers $y$, then
\begin{equation}\label{eq:startN}
\left|q-\frac12\right|\prod_i\norm{\alpha_iq-\eta_i}
\ge A\prod_{j>N}(1-\rho_j).
\end{equation}
In the cyclic construction \eqref{eq:dim}, we have $i(j)=1+((j-1)\bmod d)$ and $p(j)=j-d$ when $j>d$. At stage $2$ the first two coordinates have been updated once, with $D_1=b$ and $D_2=b^2$, while the remaining $d-2$ coordinates still contribute the factor $\frac12$ each; hence, if $v_1=v_2=0$, Lemma~\ref{lem:init} gives
\[
\min_{y\in\frac12+\Z}P_2(y)=2^{-(d-2)}A_b.
\]
Taking $\sigma_j=1$ and $v_j=0$ in \eqref{eq:startN} proves the bound $c_{b,d}$ for the shifts $\eta_i=(1+\alpha_i)/2$. Moreover,
\begin{equation}\label{eq:basic}
\lambda_j\le b^{-j}\ (j\ge3),\qquad\text{and therefore}\qquad
c_{b,d}\longrightarrow2^{-(d+1)}\quad(b\to\infty).
\end{equation}

\section{Proof of Theorem~\ref{thm:three}}
Fix $0<c<c_{b,d}$. Choose $0<t<1$ so small that
\begin{equation}\label{eq:t}
c_{b,d}(1-t/4)>c.
\end{equation}
In \eqref{eq:generalseries} take $\sigma_j=1$, $v_1=v_2=0$, and for $j\ge3$ allow the integers $v_j$ to vary independently in
\begin{equation}\label{eq:digits}
0\le v_j\le V_j,\qquad
V_j=\left\lfloor\frac{t2^{-j}(1-\lambda_j)}{2\lambda_j}\right\rfloor.
\end{equation}
Since
\[
1-(1+2v_j)\lambda_j\ge(1-\lambda_j)(1-t2^{-j}),
\]
formula \eqref{eq:startN} with $N=2$, together with $\prod_{j\ge3}(1-t2^{-j})\ge1-t/4$, gives
\begin{equation}\label{eq:uniform}
\left|q-\frac12\right|\prod_{i=1}^d\norm{\alpha_iq-\eta_i}
\ge c_{b,d}(1-t/4)>c.
\end{equation}
The shifts form a compact set $K$, since the defining series converge uniformly over the digit choices. In fact,
\begin{equation}\label{eq:digitbound}
V_j\frac{D_{j-1}}{D_j}\le\frac{t2^{-j}}{2D_{j-d}}.
\end{equation}

We prove that $K$ has Hausdorff dimension $d$. It is a Cartesian product of $d$ one-dimensional digit sets, translated by the fixed vector $((1+\alpha_i)/2)_i$. Fix a coordinate and list the stages at which it is updated as $j_1<j_2<\cdots$, so $j_{k+1}=j_k+d$. Discarding finitely many initial stages, put
\[
m_k=V_{j_k}+1,\qquad \delta_k=\frac{D_{j_k-1}}{D_{j_k}},\qquad
N_k=\prod_{h\le k}m_h.
\]
The corresponding one-dimensional set consists of numbers $\sum_{k\ge1}v_{j_k}\delta_k$, $0\le v_{j_k}<m_k$. From \eqref{eq:digitbound}, the sum $R_k$ of the maximal subsequent digit contributions satisfies
\begin{equation}\label{eq:taildim}
R_k\ll\frac{2^{-(j_k+d)}}{D_{j_k}}=o(\delta_k).
\end{equation}
Consequently, after a finite initial restriction, two distinct level-$k$ intervals are separated by at least $\delta_k/2$.

Give the choices at each stage equal probability and let $\mu$ be the resulting measure. Every level-$k$ interval has measure $N_k^{-1}$. If $\delta_k/2\le r<\delta_{k-1}/2$, an interval of radius $r$ meets a bounded number of level-$(k-1)$ intervals and at most $O(r/\delta_k)$ level-$k$ intervals. Hence, with $\ell_k=m_k\delta_k$,
\begin{equation}\label{eq:mass}
\mu(B(x,r))\ll\frac1{N_{k-1}}\min\left(1,\frac r{\ell_k}\right).
\end{equation}
By \eqref{eq:digits} and the factorial growth of $D_j$,
\begin{equation}\label{eq:dimlogs}
-\log\ell_k=(1+o(1))\log D_{j_k-d},\qquad
\log N_{k-1}=(1-o(1))\log D_{j_k-d}.
\end{equation}
Indeed, $\ell_k\asymp 2^{-j_k}/D_{j_k-d}$, and
\[
\log m_k=\log D_{j_k}-\log D_{j_k-1}-\log D_{j_k-d}+O(j_k).
\]
In the sum over $h<k$, the first and third terms telescope, while $\sum_{h<k}\log D_{j_h-1}=o(\log D_{j_k-d})$. For every $s<1$, \eqref{eq:dimlogs} gives $N_{k-1}\ell_k^s\to\infty$. Since $\min(1,u)\le u^s$, formula \eqref{eq:mass} yields $\mu(B(x,r))\ll_s r^s$ for all sufficiently small $r$. Thus each coordinate digit set has Hausdorff dimension $1$. The product of the corresponding measures proves
\begin{equation}\label{eq:full}
\Hd K=d.
\end{equation}
The same argument applies after fixing finitely many digits.

The slopes $\alpha_1,\ldots,\alpha_d$ are algebraically independent by Lemma~\ref{lem:alg}. For a nonzero polynomial
\[
F\in\Q[X_1,\ldots,X_d,Y_1,\ldots,Y_d],
\]
the polynomial $F(\alpha_1,\ldots,\alpha_d,Y_1,\ldots,Y_d)$ is therefore not identically zero. Its zero set in $\R^d$ has Hausdorff dimension at most $d-1$. The union of these zero sets, over all nonzero rational polynomials $F$, also has Hausdorff dimension at most $d-1$. Deleting this union from $K$ preserves dimension $d$ and leaves precisely those shifts jointly algebraically independent with the slopes. This proves Theorem~\ref{thm:three}(ii).

For part (iii), observe that for every integer $k$ and every $\mathbf m\in\Z^d$,
\begin{equation}\label{eq:translate}
\liminf_{|q|\to\infty}|q|\prod_i\norm{\alpha_iq-(\eta_i+k\alpha_i+m_i)}
=\liminf_{|q|\to\infty}|q|\prod_i\norm{\alpha_iq-\eta_i}.
\end{equation}
Joint algebraic independence is preserved by this rational affine change of shifts. Since $1,\alpha_1,\ldots,\alpha_d$ are linearly independent over $\Q$, Kronecker's theorem implies that
\[
\{k(\alpha_1,\ldots,\alpha_d)+\mathbf m:k\in\Z,\ \mathbf m\in\Z^d\}
\]
is dense in $\R^d$. Every sufficiently small cylinder of $K$ still has dimension $d$, and a suitable translate of such a cylinder lies inside any prescribed nonempty open set $U$. Applying \eqref{eq:uniform} and \eqref{eq:translate} proves (iii).

\section{Concluding remark}\label{sec:concl}
Suppose $\alpha_i$ is irrational and $\eta_i\notin\Z+\Z\alpha_i$ for at least one $i$. By Minkowski's theorem (see \cite[Chapter~III, Theorem~II]{cassels}) there are infinitely many integers $q$ such that
\[
|q|\norm{\alpha_iq-\eta_i}<\frac14.
\]
Since every other factor $\norm{\alpha_lq-\eta_l}$ is at most $1/2$, it follows that
\begin{equation}\label{eq:upper}
\liminf_{|q|\to\infty}|q|\prod_{l=1}^d\norm{\alpha_lq-\eta_l}\le\frac1{2^{d+1}}.
\end{equation}
The nonresonance hypothesis holds if all $2d$ numbers $\alpha_1,\ldots,\alpha_d,\eta_1,\ldots,\eta_d$ are algebraically independent. On the other hand, Theorem~\ref{thm:three} and \eqref{eq:basic} show that for every $c<2^{-(d+1)}$ there are algebraically independent numbers for which the lower limit is at least $c$. Thus
\[
\sup\liminf_{|q|\to\infty}|q|\prod_{i=1}^d\norm{\alpha_iq-\eta_i}=\frac1{2^{d+1}},
\]
where the supremum is taken over jointly algebraically independent slopes and shifts. In particular, the sharp supremum in dimension two is $1/8$.

\medskip
\noindent\textbf{AI declaration.} As explained at the beginning of this note, the results and proofs of this note were obtained by an AI system, which was given the text of \cite{moshnew} together with the questions (a)--(c). The authors have checked the arguments and take full responsibility for the content of the paper.

\medskip
\noindent\textbf{Acknowledgements.} The research of the first author is supported by the Austrian Science Fund (FWF), project PAT1961524.

\end{document}